\documentclass[11pt,a4paper]{article}
\usepackage[margin=22mm,top=20mm,bottom=20mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,array,hyperref,fancyhdr}
\definecolor{ink}{HTML}{123449}
\definecolor{accent}{HTML}{096861}
\hypersetup{colorlinks=true,urlcolor=accent,citecolor=accent,linkcolor=accent,
pdftitle={An eventual recurrence for every fixed capacity of the bridge and torch problem},
pdfauthor={Daniel Cahill (research direction); AI-assisted proof and manuscript}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{corollary}{Corollary}
\title{\textcolor{ink}{An eventual recurrence for every fixed capacity\\ of the bridge and torch problem}}
\author{Daniel Cahill\\ \small Independent researcher, Ireland}
\date{31 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Let $T_c(n)$ be the minimum time for $n$ people with crossing times
$1,2,\ldots,n$ to cross a bridge of capacity $c$ using one torch.
Ern and Sayson determined $T_3(n)$ and asked whether an equally short
description exists for each small fixed capacity. We prove that, for
every fixed integer $c\geq3$,
\[
T_c(n+2c)=T_c(n)+2n+3c+9
\]
for all sufficiently large $n$, with an explicit polynomial
threshold in $c$. Thus $T_c(n)$ is eventually a quadratic
quasipolynomial of period dividing $2c$. The proof uses local weights,
a quantitative bound on exceptional moves, and the extraction of a
removable six-move segment from any sufficiently long optimal schedule.
It does not restrict the original scheduling rules or assume a canonical
optimal form. The full result, with literal legal moves, is formalized
in Lean 4.
\end{abstract}


\section{The conjecture and the exact model}
There are $n$ travelers, numbered $1,\ldots,n$. Traveler $i$ needs
$i$ units of time to cross. The bridge has capacity $c$, and there
is a single torch. A move consists of any nonempty subset of at
most $c$ travelers on the torch's current bank. They cross together
with the torch in time equal to the largest traveler label in the
subset. All travelers and the torch start on the left; all must reach
the right. Only the sum of move durations is minimized. In particular,
returns may involve several travelers, and a traveler may cross
in either direction several times.

Let $T_c(n)$ denote the least total duration of a legal finite schedule.
This is a natural-number minimum: a finite schedule exists for
$c\geq2$, and the nonempty set of possible total durations has a least
element. The general instance optimization problem is already solved:
Rote \cite{rote} treated capacity two, and Backhouse and Truong
\cite{bt} gave a dynamic programming algorithm for arbitrary capacities
and crossing times. That algorithm uses an additional, generally
unbounded, excess parameter. It does not by itself give a recurrence
of bounded order in the single variable $n$ for each fixed $c$.

Ern and Sayson \cite{ern}, Section 3, immediately after Example 23,
conjectured the existence of a short closed formula or a bounded-order
recurrence in the consecutive-time family for each small fixed
capacity $c\geq4$, by analogy with their period-six quadratic for
$c=3$. Their local-weight method is an important precursor to our
proof. We settle the question for every fixed capacity, without using
the older schedule-to-dynamic-programming reduction as an assumption.

\begin{theorem}\label{main}
Let $c\geq3$ be an integer. Define
\[
\begin{split}
S_c&=5c^2+30c+5,\qquad P_c=2cS_c,\\
H_c&=S_c+5,\qquad B_c=H_c+(c+2)P_c,\\
N_c&=c(14B_c+14).
\end{split}
\]
Then for every integer $n\geq N_c$,
\begin{equation}\label{rec}
T_c(n+2c)=T_c(n)+2n+3c+9.
\end{equation}
\end{theorem}
The threshold is deliberately conservative; neither it nor the least
period of the quadratic correction is asserted to be optimal.

\begin{corollary}\label{quasi}
For every fixed $c\geq3$, there are rational constants
$C_{c,0},\ldots,C_{c,2c-1}$ such that, for $n\geq N_c$,
\[
T_c(n)=\frac{n^2+(c+9)n}{2c}+C_{c,n\bmod 2c}.
\]
In particular a constant-coefficient homogeneous recurrence of order
at most $2c+2$ holds in this range:
\[
\begin{split}
&T_c(n+2c+2)-2T_c(n+2c+1)+T_c(n+2c)\\
&\hspace{20mm}=T_c(n+2)-2T_c(n+1)+T_c(n).
\end{split}
\]
Capacity two has the earlier explicit formula recalled by Ern and
Sayson \cite[Theorem~1]{ern}; it is not part of the novelty claim.
\end{corollary}

\section{A local weight inequality and equality types}
Throughout, fix $c\geq3$. Write
\[
\gamma=\frac92,\qquad M=4c,\qquad
a_i=\frac{i}{c}+\frac12+\frac4c.
\]
Assign positive weights
\[
w_i=\begin{cases}
7/2,&i=1,\\
5/2,&i=2,\\
3/2,&i=3,\\
1/2,&4\leq i\leq M,\\
a_i,&i>M.
\end{cases}
\]
For a legal move whose traveler set is $A$, let $j=\max A$.
Give a forward move slack
\[
\sigma(A,+)=j+\gamma-\sum_{i\in A}w_i
\]
and give a return slack
\[
\sigma(A,-)=j-\gamma+\sum_{i\in A}w_i.
\]
Forward means left to right, and return means right to left.

\begin{lemma}\label{local}
Every move has nonnegative slack. A zero-slack forward move is
either the triple $\{1,2,3\}$ or a block
$\{j-c+1,j-c+2,\ldots,j\}$ of exactly $c$ consecutive labels,
all greater than $M$. A zero-slack return is a singleton with
label in $\{1,2,3,4\}$.
\end{lemma}
\begin{proof}
For returns, $j+w_j\geq\gamma$, with equality exactly for
$j=1,2,3,4$. All other travelers contribute positive additional
weights, whence the claim.

For a forward move with $j\leq M$, positivity bounds its weight
by the weight of all labels at most $j$. For $j=1,2$ these sums
are $7/2$ and $6$, respectively, strictly below $j+\gamma$.
For $3\leq j\leq M$ the sum is $j/2+6\leq j+\gamma$,
with equality only when $j=3$ and all three labels are included.

For $j>M$, put $I=\{j-c+1,\ldots,j\}$. Each hypothetical weight
$a_i$ for $i\in I$ is greater than $7/2$, and the $a_i$ increase
strictly with $i$. Actual weights of low labels are all at most
$7/2$, and actual high-label weights are exactly $a_i$. For
$i\in A\cap I$, $w_i\leq a_i$, strictly if $i\leq M$.
Every weight on $A\setminus I$ is strictly less than
$a_{j-c+1}$, whereas every hypothetical weight on
$I\setminus A$ is at least that value. Since $|A|\leq |I|=c$,
\[
\sum_{i\in A} w_i\leq\sum_{i\in I}a_i=j+\gamma.
\]
Equality requires $A\setminus I=\varnothing$, $A=I$ and no low
labels in $A$. This proves the claimed equality types.
\end{proof}

\section{Bounded total slack in an optimum}
Define the quadratic and the total assigned weight by
\[
F(n)=\sum_{i=1}^n a_i=\frac{n^2+(c+9)n}{2c},\qquad
W(n)=\sum_{i=1}^n w_i .
\]
For any completed schedule, each traveler crosses forward exactly one
more time than they return. The torch likewise makes exactly one more
forward than return move. Summing the local expressions, with signs
according to the direction, gives the identity
\begin{equation}\label{global}
\sum_{\text{moves}}\sigma=\text{total duration}+\gamma-W(n).
\end{equation}
No restriction on the number of participants in a return was used.

\begin{lemma}\label{upper}
For every $n\geq3$,
\[
T_c(n+2c)\leq T_c(n)+2n+3c+9.
\]
Moreover, for every $n\geq1$,
\[
T_c(n)\leq F(n)+4c^2+4c.
\]
Every optimal schedule has total slack at most $S_c$, and at most
$P_c$ moves of positive slack.
\end{lemma}
\begin{proof}
Introduce $2c$ new travelers of labels $n+1,\ldots,n+2c$.
Before any schedule for the old travelers insert the following
six moves, where an arrow indicates direction:
\[
\begin{array}{ccl}
1&\rightarrow&\{1,2,3\},\\
2&\leftarrow&\{1\},\\
3&\rightarrow&\{n+c+1,\ldots,n+2c\},\\
4&\leftarrow&\{2\},\\
5&\rightarrow&\{n+1,\ldots,n+c\},\\
6&\leftarrow&\{3\}.
\end{array}
\]
All old travelers and the torch are restored to the left, while
the new travelers remain on the right. The inserted cost is
$3+1+(n+2c)+2+(n+c)+3=2n+3c+9=F(n+2c)-F(n)$.
This establishes the one-sided recurrence.

For $1\leq n\leq 2c+2$, a simple feasible schedule takes
traveler $1$ with each traveler $i=2,\ldots,n$, returns
traveler $1$ after each pair, then sends traveler $1$ across
alone. Its cost is at most $n(n+3)/2\leq4c^2+4c$. For
$n>2c+2$, repeatedly applying the insertion inequality and
subtracting the matching difference of $F$ reduces to a base
value in $[3,2c+2]$. Thus the displayed upper bound holds.

Only the first $4c$ weights differ from their hypothetical values
$a_i$, and these hypothetical weights are less than $6$ there.
It follows that $W(n)\geq F(n)-24c$. By \eqref{global},
an optimal schedule has slack at most
$4c^2+4c+24c+9/2\leq S_c$.
Each slack is a multiple of $1/(2c)$, so there can be no more
than $2cS_c=P_c$ positive-slack moves.
\end{proof}

\section{A bounded number of exceptional moves}
For an optimal schedule, every label greater than $H_c=S_c+5$
crosses forward exactly once and never returns: a return with
such a label would have slack at least its label minus $\gamma$,
which already exceeds the entire available slack $S_c$.

Call a move \emph{bad} if it is of any of the following three
types:
\begin{enumerate}
\item a positive-slack move;
\item a return of the singleton $\{4\}$;
\item a forward move containing a label in $(M,H_c]$.
\end{enumerate}
The categories need not be disjoint.
There are at most $P_c$ moves of the first type. Every forward
move containing traveler $4$ has positive slack by Lemma
\ref{local}; since the number of returns of this traveler is one
less than the number of its forward occurrences, at most $P_c$
moves have the second type.

For the third type, count incidences of travelers in $(M,H_c]$
with forward moves. Every such traveler makes one more
forward crossing than return crossing. Every return involving
such a traveler has positive slack by Lemma \ref{local},
so the total number of their return incidences is at most
$cP_c$. There are at most $H_c$ travelers in the interval.
Hence at most $H_c+cP_c$ forward moves have the third type.
The total number of bad moves is at most $B_c$.

Every other move is \emph{good}. By the exact zero-slack
classification, a good forward is either $\{1,2,3\}$ or a
complete consecutive $c$-block all of whose labels are greater
than $H_c$. A good return is a singleton in $\{1,2,3\}$.
Each triple forward is good.

\begin{lemma}\label{cycle}
When $n\geq N_c$, any optimal schedule contains a contiguous
six-move segment consisting of the forward triple $\{1,2,3\}$,
then three distinct singleton returns of its members
interspersed with two good complete $c$-block forward moves.
\end{lemma}
\begin{proof}
Write $b$ for the number of bad moves, and $g$ for the number
of triple forwards. Suppose no two triple forwards occur within
one contiguous good segment. Breaking the schedule at the $b$
bad moves gives at most $b+1$ good segments, so $g\leq b+1$.

Each of travelers $1,2,3$ makes no more than $g+b$ forward
crossings: any good forward involving it must be a triple.
Its number of returns is one less, and in particular at most
$g+b$. Thus the number of good returns is at most
$3(g+b)$, and the number of all returns is at most $3g+4b$.
Since the torch alternates and there is one more forward move,
the total number of moves is at most
\[
2(3g+4b)+1\leq14b+7\leq14B_c+7.
\]
On the other hand each traveler crosses at least once in a
forward move, which contains at most $c$ travelers.
Therefore the total number of moves is at least
$n/c\geq14B_c+14$, a contradiction.

Choose two successive triple forwards in one good segment.
After the first of them all three travelers are on the right;
before the second all three must be on the left. Between
the two there are no other triple forwards, so these travelers
can only return in singleton good moves. There must be exactly
three such returns, one for each traveler. Torch alternation
forces precisely two intervening forwards, both of complete
consecutive high-label $c$-blocks. The six-move segment ending at
the third singleton return has restored the torch and every
surviving traveler to their initial side within the segment.
\end{proof}

\section{Delete the segment and recover the lower bound}
Let $n\geq N_c$. In the segment from Lemma \ref{cycle},
the two consecutive blocks are disjoint: their members have
labels greater than $H_c$, so each can cross forward only once.
Order their largest labels as $j<k$. The blocks consist of
$[j-c+1,j]$ and $[k-c+1,k]$ intersected with the integers,
and $j+c\leq k$. None of these travelers occurs in any other
move.

Delete both blocks of travelers, and delete all six moves.
Relabel every surviving traveler by increasing rank, namely
\[
\rho(i)=i-c\,\mathbf{1}_{i>j}-c\,\mathbf{1}_{i>k}.
\]
This is an increasing bijection from the surviving label set
onto $\{1,\ldots,n-2c\}$. Removing the six-move segment
preserves the original direction constraints: the torch
returns to its starting bank; travelers $1,2,3$ each make one
forward and one return; all other surviving travelers are
unaffected. Therefore the shortened, relabeled sequence
is a legal schedule for $n-2c$ travelers.

Let $m_j$ count retained moves whose largest old label exceeds
$j$, and $m_k$ count those whose largest old label exceeds $k$.
Every surviving traveler greater than $j$ contributes to at
least one such move, and there are exactly $n-j-c$ such
travelers (only the upper deleted block lies above $j$).
Likewise the $n-k$ travelers above $k$ have at least one move
counted by $m_k$. By capacity,
\[
c m_j\geq n-j-c,\qquad c m_k\geq n-k.
\]
An old retained maximal label drops by $c$ if it exceeded $j$,
and by another $c$ if it exceeded $k$, because rank relabeling
is increasing on the surviving labels. Thus the retained
moves save exactly $c m_j+c m_k$ in total duration.
The removed high forwards cost $j+k$, and the four other
removed moves cost $3+1+2+3=9$. The total cost reduction is
at least
\[
j+k+9+c m_j+c m_k\geq2n-c+9 .
\]
Consequently
\[
T_c(n-2c)+2n-c+9\leq T_c(n).
\]
Apply this at $n+2c$ and combine it with Lemma \ref{upper}.
The bounds match exactly and yield \eqref{rec}.
Theorem \ref{main} follows. Since the difference of $F$ at
arguments $n+2c$ and $n$ is also $2n+3c+9$, the quantity
$T_c(n)-F(n)$ is eventually periodic. Applying two successive
forward differences to \eqref{rec} proves the homogeneous
recurrence in Corollary \ref{quasi}.

\section{Formal verification and reproduction}
The accompanying Lean 4 project represents each move by a direction
and a finite set of natural-number traveler labels. The theorem
\texttt{TorchCapacity.literal\_model} proves equivalence between the
individual alternating traces and a literal state-transition model
that records every traveler's bank and the torch's bank. The minimum
\texttt{T} is defined as the least natural-number cost of a legal finite
sequence, with existence and lower-minimum properties established by
\texttt{T\_exists} and \texttt{T\_le}.

Weights and slack are scaled by $2c$ to work exactly over natural
numbers. The formal proof checks the local equality classification,
the global incidence identity, the insertion and bounded slack,
the six-move extraction, preservation of every surviving traveler's
trace, the rank bijection and the two covering-count savings.
The final declarations are
\texttt{eventual\_recurrence}, \texttt{homogeneous\_recurrence},
and \texttt{quasipolynomial\_identity}. No dynamic programming oracle,
finite sampling assumption, or unproved schedule normalization enters
the Lean proof. The project is pinned to Lean 4.19.0 and Mathlib;
the accompanying logs provide a clean project build and independent
trust-zero source and compiled-import axiom audits of 25 central
declarations. Only Lean's standard axioms of propositional
extensionality, classical choice and quotient soundness are used.
An optional integer diagnostic program is included, but not used in
the formal proof.

\noindent\textbf{AI assistance.}
AI tools assisted with mathematical exploration, the development
and checking of the proof, Lean formalization, and manuscript
preparation. The relevant prior mathematical results are cited
explicitly. This manuscript is prepared for author and independent
review, not represented as a peer-reviewed publication.

\end{document}